\documentclass[12pt]{amsart}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage[hidelinks,bookmarks=false,pdfusetitle,pdfauthor={Kevin Beanland and Adi Tcaciuc}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dnorm}[1]{\lVert#1\rVert_*}
\newcommand{\Norm}[1]{\Big\lVert#1\Big\rVert}
\newcommand{\Dnorm}[1]{\Big\lVert#1\Big\rVert_*}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Nz}{\mathbb{N}_0}

\newcommand{\BB}{\mathcal{B}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\Sc}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\fin}[1]{[#1]^{<\infty}}
\newcommand{\cat}{{}^\frown}
\newcommand{\veps}{\varepsilon}

\definecolor{leaffill}{HTML}{E5F4EE}
\definecolor{leafline}{HTML}{326C57}
\definecolor{leaftext}{HTML}{224F42}
\definecolor{nodefill}{HTML}{E2E2E2}
\definecolor{nodeline}{HTML}{5E5E5E}
\definecolor{nodetext}{HTML}{444444}
\definecolor{edgeline}{HTML}{878787}
\tikzset{
  tree box/.style={rounded corners=4pt, line width=.4pt, inner sep=0pt, minimum width=1.5cm, minimum height=1.05cm},
  parent node/.style={tree box, draw=nodeline, fill=nodefill, text=nodetext},
  leaf node/.style={tree box, draw=leafline, fill=leaffill, text=leaftext},
  tree title/.style={anchor=base},
  row label/.style={anchor=west, font=\small, text=nodeline}
}
\newcommand{\treeedges}[2]{\foreach \child in {#2} \draw[edgeline, line width=.6pt] (#1.south)--(\child.north);}
\newcommand{\markpos}[2]{\begin{tabular}{@{}c@{}}#1\\[-3pt]\footnotesize\color{.!80}$#2$\end{tabular}}
\newcommand{\legendbox}[1]{\tikz[baseline=-.6ex]\node[#1, rounded corners=2pt, minimum width=.4cm, minimum height=.4cm]{};\ }

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}

\begin{document}
\baselineskip 18pt

\title{The bounded distortion problem}

\author[K.~Beanland]{Kevin Beanland}
\address[Kevin Beanland]{Department of Mathematics, Washington and Lee University,\newline Lexington, Virginia, USA}

\author[A.~Tcaciuc]{Adi Tcaciuc}
\address[Adi Tcaciuc]{Department of Mathematics and Statistics, MacEwan University,\newline Edmonton, Alberta, Canada}

\date{December 31, 2026 (version 23a)}

\begin{abstract}
We show that Tsirelson's original space $T^*$ has distortion constant $2$. More generally, we prove that for every $0<\theta<1$ all the infinite dimensional subspaces of the dual of the Tsirelson space $T_\theta$ have distortion constant $1/\theta$.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

In 1991 Schlumprecht \cite{Sch91} constructed the first example of an arbitrarily distortable Banach space. In the same paper he asked whether every distortable Banach space is arbitrarily distortable. This question became known as the \emph{bounded distortion problem} (see also the survey \cite{OS03} and Problem~11 in \cite{DLT10}).

In this paper we give a negative answer to Schlumprecht's question. We show that \mbox{Tsirelson's} original space is distortable and has distortion constant $2$. More generally, we prove that for every $D>1$ there exists a reflexive Banach space with an unconditional basis all of whose infinite dimensional subspaces have distortion constant $D$.

We recall the relevant definitions. Let $(X,\norm\cdot)$ be an infinite dimensional real Banach space. All subspaces are assumed to be closed. For an equivalent norm $\abs\cdot$ on $X$ put
$$
d(X,\abs\cdot)=\inf_Y\ \sup\Big\{\frac{\abs x}{\abs y}: x,y\in Y,\ \norm x=\norm y=1\Big\},
$$
where the infimum is taken over all infinite dimensional subspaces $Y$ of $X$. The \emph{distortion constant} of $X$ is $D(X)=\sup d(X,\abs\cdot)$, where the supremum is taken over all the equivalent norms on $X$. The space $X$ is called \emph{distortable} if $D(X)>1$, and \emph{arbitrarily distortable} if $D(X)=\infty$.

Clearly $D(X)\le D(Y)$ for every infinite dimensional subspace $Y$ of $X$.

Thus we seek a Banach space $X$ with $1<D(X)<\infty$. In our examples $D(Y)=D(X)$ for every such $Y$.

In 1964 James \cite{Ja64} proved that $c_0$ and $\ell_1$ are not distortable. It follows from the work of Milman \cite{Mi71} (see also \cite[Theorem~1.9]{OS03}) that every Banach space without distortable subspaces contains a copy of $c_0$ or of $\ell_p$ for some $1\le p<\infty$. In 1974 Tsirelson \cite{Ts74} constructed the first example of a Banach space containing none of these classical spaces. It follows from Milman's result that every infinite dimensional subspace of Tsirelson's space contains a distortable subspace.

\enlargethispage{\baselineskip}
The question whether $\ell_p$ is distortable for $1<p<\infty$ became known as the \emph{distortion problem}. It remained open for many years even for $\ell_2$. Using the space constructed in \cite{Sch91}, Odell and Schlumprecht solved the distortion problem by showing that $\ell_2$ and, more generally, $\ell_p$ for every $1<p<\infty$, are arbitrarily distortable (see \cite{OS93} and \cite[Theorem~3.2]{OS94}). Tomczak-Jaegermann \cite{To96} proved that every Banach space of type $p>1$ contains an arbitrarily distortable subspace (see also Maurey \cite{Ma95}). She also proved that every hereditarily indecomposable Banach space is arbitrarily distortable. Several classes of mixed Tsirelson spaces have also been shown to be arbitrarily distortable (see \cite{AD97} and \cite{AO99}).

A Banach space $X$ is said to be of \emph{bounded distortion} if there exists a constant $C<\infty$ such that $D(Y)\le C$ for every infinite dimensional subspace $Y$ of $X$ (see \cite[Definition~6.1]{OTW97}). Milman and Tomczak-Jaegermann \cite{MT93} proved that every Banach space of bounded distortion contains a subspace which is either asymptotic $\ell_p$ for some $1\le p<\infty$ or asymptotic $c_0$. Both alternatives occur among the spaces considered in connection with this problem, namely Tsirelson's space and its dual (see \cite{OTW97}, \cite{OT00} and \cite{BCM16}). Let $T$ be the space described by Figiel and Johnson \cite{FJ74}, whose dual $T^*$ is the space originally constructed by Tsirelson. Then $T$ is asymptotic $\ell_1$ and $T^*$ is asymptotic $c_0$.

Schlumprecht \cite{Sch91} also asked if $T$ is arbitrarily distortable. Odell, Tomczak-Jaegermann and Wagner \cite[Proposition~2.7]{OTW97} proved that $D(T)\ge2$ and observed that, more generally, $D(T_\theta)\ge1/\theta$ for $0<\theta<1$ (see the paragraph following Definition~6.1 in \cite{OTW97}). They also obtained upper estimates for certain classes of equivalent norms on $T$. Odell and Tomczak-Jaegermann \cite{OT00} proved that a natural sequence of equivalent norms on $T$, defined using the Schreier families of finite order, does not arbitrarily distort any subspace of $T$.

Rosenthal asked whether $T$ or $T^*$ is distortable with finite distortion constant (see Problem~12 in \cite{DLT10}). We answer this question for $T^*$ and, more generally, for $T_\theta^*$.

We recall the definition of $T_\theta$ in Section~\ref{tsir}. With our notation $T_{1/2}=T$. We denote the norm of $T_\theta^*$ by $\dnorm\cdot$. Our main result is the following.

\newpage
\begin{theorem}\label{main}
Let $0<\theta<1$. Then $D(W)=1/\theta$ for every infinite dimensional subspace $W$ of $T_\theta^*$. More precisely, $D(W)\ge1/\theta$ and, if $q$ is an equivalent norm on $W$ and $\veps>0$, then there exist an infinite dimensional subspace $Y$ of $W$ and~$c>0$~such~that
$$
c\dnorm y\le q(y)\le\Big(\frac1\theta+\veps\Big)c\dnorm y\ \mbox{ for all }y\in Y.
$$
\end{theorem}

Taking $\theta=1/2$ we obtain that every infinite dimensional subspace of $T^*$ has distortion constant $2$. Since $T_\theta$ is reflexive and its unit vector basis is unconditional, taking $\theta=1/D$ gives the following corollary.

\begin{corollary}\label{everyD}
For every $D>1$ there exists a reflexive Banach space with an unconditional basis such that all its infinite dimensional subspaces have distortion constant~$D$.
\end{corollary}

The fact that the distortion constants in Theorem~\ref{main} can be taken arbitrarily close to one has another consequence. In the result of Milman mentioned above, the assumption that $X$ has no distortable subspace cannot be replaced by the assumption that $X$ itself is not distortable.

\begin{corollary}\label{nondist}
There exists a reflexive Banach space $X$ with an unconditional basis such that $D(X)=1$ and $X$ contains no copy of $c_0$ or of $\ell_p$ for any $1\le p<\infty$. Moreover, $X$ remains nondistortable under every equivalent renorming.
\end{corollary}

For the lower estimate we use the duals $q_k$ of the norms considered for $T$ by Odell, Tomczak-Jaegermann and Wagner in \cite[Proposition~2.7]{OTW97}, with $T_\theta$ in place of $T$. We prove in Proposition~\ref{lower} that for every infinite dimensional subspace $W$ of $T_\theta^*$,
$$
d(W,q_k)=\frac{1-(1-\theta)^k}{\theta}.
$$
Letting $k\to\infty$ gives $D(W)\ge1/\theta$.

For the reverse inequality let $q$ be an equivalent norm on $W$. We may assume, after a small perturbation and a rescaling, that $W$ is a block subspace and that the supremum of $q$ on the unit sphere of every block subspace of $W$ is between $1$ and $1+\delta$. We seek a block subspace on whose unit sphere $q$ is bounded below by $\theta-3\delta$.

The blocks must be chosen before we know the coefficients of a linear combination. A finite combinatorial lemma gives us a tree in which the depths of the leaves reflect the sizes of these coefficients. We use this tree to find a functional dominated by $q$ which gives the desired lower estimate. In doing so we have to omit some terms of a sum. The point is that the indices of the omitted terms form a member of a fixed compact hereditary family. Lemma~\ref{delete} allows us to make the loss small simultaneously for every member of this family.

We obtain the estimate on the spans of blocks indexed by sets in a well-founded tree of arbitrarily large countable rank. Since the blocks are chosen from a fixed countable set, the tree of all finite block sequences satisfying the estimate must have an infinite branch.

We give the combinatorial results in Sections~\ref{prelim}--\ref{embed} and prove the lower estimate for $D(W)$ in Section~\ref{tsir}. Sections~\ref{averages}--\ref{proof} are devoted to the upper estimate. In the final remarks we prove Corollary~\ref{nondist} and give a consequence of Theorem~\ref{main} for quotients of $T_\theta$.

\section{Trees and fronts}\label{prelim}

Put $\N=\{1,2,\dots\}$ and $\Nz=\N\cup\{0\}$. We denote by $\fin M$ the family of all finite subsets of $M\subseteq\N$, and we put $\max\emptyset=0$ and $\min\emptyset=+\infty$. We identify a finite subset of $\N$ with its increasing enumeration. For two finite sequences $s$ and $t$ we write $s\sqsubseteq t$ if $s$ is an initial segment of $t$, and $s\sqsubset t$ if moreover $s\ne t$. We denote by $s\cat t$ their concatenation and by $s\cat x$ the sequence obtained by appending the term $x$ to $s$.

\smallskip

\noindent\textbf{Trees and ranks.} A \emph{tree on a set $\Lambda$} is a nonempty family of finite sequences in $\Lambda$ closed under taking initial segments (see \cite[Section~2]{Ke95} and \cite{AA92}). A tree $\TT$ is \emph{well founded} if there is no infinite sequence with all its finite initial segments in $\TT$. If $\TT$ is well founded and $\Lambda$ is countable we define the \emph{rank} of $s\in\TT$ by
$$
r_{\TT}(s)=\sup\{r_{\TT}(s\cat x)+1: s\cat x\in\TT\},
$$
where $x\in\Lambda$ and the supremum of the empty set is zero, and we put $\rk(\TT)=r_{\TT}(\emptyset)$. These are countable ordinals, and $r_{\TT}(t)<r_{\TT}(s)$ whenever $s\sqsubset t$ are in $\TT$ (see e.g. \cite{Ke95}, Section 2.E).

In particular, any nonempty family of finite subsets of $\N$ closed under taking initial segments is a tree on $\N$.

\smallskip

\noindent\textbf{Plane trees.} We shall also use finite rooted ordered trees, usually called \emph{plane trees}. These are finite rooted combinatorial trees (see \cite[Section 3.1]{LR05}) with a linear order on the children of each node. We represent them as particular trees on $\N$ (see \cite{Ne86} and \cite[Section 1.1]{LG05}). More precisely, a plane tree is a finite tree $S$ on $\N$ such that for each $u\in S$ there exists an integer $k\ge0$ for which
$$
u\cat h\in S\quad\Longleftrightarrow\quad 1\le h\le k\qquad(h\in\N).
$$
The elements of $S$ are called \emph{nodes}, the empty sequence $\emptyset$ is the \emph{root}, and $u\cat1,\dots,u\cat k$ are the \emph{children} of $u$, in this order. We denote their number by $\deg_S(u)$, or simply by $\deg(u)$. A \emph{leaf} is a node without children, and the \emph{depth} of $u=(u_1,\dots,u_d)$ is $\abs u=d$. We order $S$ lexicographically, with initial segments first, and write $u<v$ for this order.

The entries of $u$ specify its position in the tree. For example, $(2,1)$ is the first child of the second child of the root (see Figure~\ref{twotrees}). When the meaning is clear from the context we shall simply use the word \emph{tree}.

\begin{figure}[ht]
\begin{tikzpicture}[y=1.7cm]
\foreach \d in {0,1,2} \node[row label] at (-4.6,-\d) {Depth $\d$};
\node[tree title] at (0,.5) {A plane tree};
\node[parent node] (a) at (0,0) {$\emptyset$};
\node[leaf node] (a1) at (-1.8,-1) {$(1)$};
\node[parent node] (a2) at (0,-1) {$(2)$};
\node[leaf node] (a3) at (1.8,-1) {$(3)$};
\node[leaf node] (a21) at (-.9,-2) {$(2,1)$};
\node[leaf node] (a22) at (.9,-2) {$(2,2)$};
\treeedges{a}{a1,a2,a3}
\treeedges{a2}{a21,a22}
\begin{scope}[xshift=6.6cm]
\node[tree title] at (0,.5) {A tree on $\N$};
\node[parent node] (b) at (0,0) {\markpos{$\emptyset$}{\emptyset}};
\node[leaf node] (b1) at (-1.8,-1) {\markpos{$\{5\}$}{(1)}};
\node[parent node] (b2) at (0,-1) {\markpos{$\{6\}$}{(2)}};
\node[leaf node] (b3) at (1.8,-1) {\markpos{$\{10\}$}{(3)}};
\node[leaf node] (b21) at (-.9,-2) {\markpos{$\{6,8\}$}{(2,1)}};
\node[leaf node] (b22) at (.9,-2) {\markpos{$\{6,9\}$}{(2,2)}};
\treeedges{b}{b1,b2,b3}
\treeedges{b2}{b21,b22}
\end{scope}
\end{tikzpicture}

\medskip
{\small\legendbox{parent node}Node with children\qquad\legendbox{leaf node}Leaf}
\caption{On the left is a plane tree $S$. On the right is a tree on $\N$ of the same shape, with the position of each node written below it. For instance, the set $\{6,8\}$ corresponds to the node $(2,1)$ of $S$.}\label{twotrees}
\end{figure}

A \emph{marked tree} is a pair $(S,\ell)$, where $S$ is a plane tree and $\ell\colon S\to\N$ is strictly increasing with respect to the lexicographic order on $S$. We call $\ell(u)$ the \emph{mark} of $u$. For example, in Figure~\ref{desctree} the node at position $(2,1)$ has mark $8$.

\smallskip

\noindent\textbf{Fronts.}

\begin{definition}\label{front}
Let $\BB\subseteq\fin\N$ and let $M\subseteq\N$ be infinite. Put $\BB|M=\{b\in\BB:b\subseteq M\}$. We say that $\BB$ is a \emph{front} on $M$ if no element of $\BB$ is a proper initial segment of another element of $\BB$, and every infinite subset of $M$ has an initial segment that belongs to $\BB$.
\end{definition}

Clearly, a front on $M$ is also a front on every infinite subset of $M$. Fronts are often obtained from well-founded trees on $\N$ in the following way.

\begin{lemma}\label{treefront}
Let $\CC\subseteq\fin\N$ be a well-founded tree on $\N$, and suppose that for every $c\in\CC$ that is not maximal in $\CC$ with respect to $\sqsubseteq$ we have $c\cup\{n\}\in\CC$ for all but finitely many $n\in\N$. Denote by $\BB$ the set of the maximal elements of $\CC$. Then every infinite set $M\subseteq\N$ contains an infinite set $M'$ such that $\BB$ is a front on $M'$.
\end{lemma}

\begin{proof}
Choose inductively $m_1<m_2<\dots$ in $M$ such that $c\cup\{m_j\}\in\CC$ for all $c\in\CC$ that are not maximal and are contained in $\{m_1,\dots,m_{j-1}\}$. This is possible since there are finitely many such $c$. Put $M'=\{m_1,m_2,\dots\}$ and let $L\subseteq M'$ be infinite. If no initial segment of $L$ belongs to $\BB$, then it follows by induction that all the initial segments of $L$ belong to $\CC$. Indeed, $\emptyset\in\CC$, and if $c\in\CC$ is an initial segment of $L$, then $c$ is not maximal, hence by adding to $c$ the next element of $L$ we obtain an element of $\CC$. This contradicts the fact that $\CC$ is well founded. Clearly, no element of $\BB$ is a proper initial segment of another one.
\end{proof}

We shall use the following theorem of Nash-Williams \cite{NW65} (see also \cite{AT05}).

\begin{theorem}\label{nw}
Let $\BB$ be a front on the infinite set $M$ and suppose that $\BB|M=\BB_1\cup\dots\cup\BB_m$. Then there exist an infinite set $N\subseteq M$ and $1\le j\le m$ such that $\BB|N\subseteq\BB_j$.
\end{theorem}

\noindent\textbf{Descent trees.} For each countable ordinal $\zeta>0$ we fix a sequence $(\zeta[n])_{n\in\N}$ of ordinals smaller than $\zeta$ such that $\zeta[n]=\eta$ for all $n$ if $\zeta=\eta+1$, and $(\zeta[n])$ is non-decreasing and converges to $\zeta$ if $\zeta$ is a limit ordinal. For a countable ordinal $\alpha$, an \emph{$\alpha$-descent tree} is a marked tree $(U,\ell)$ such that for the ordinals defined by
\begin{equation}\label{ordinals}
o(\emptyset)=\alpha,\qquad o(u\cat h)=o(u)[\ell(u)]\mbox{ for the children }u\cat h\mbox{ of }u,
\end{equation}
we have that $u$ is a leaf when $o(u)=0$, and $\deg(u)=\ell(u)$ when $o(u)>0$. For example, a $1$-descent tree consists of the root, with a mark $n$, and of its $n$ children, which are leaves and have marks larger than $n$. In Figure \ref{desctree} we draw a $2$-descent tree.

\begin{figure}[ht]
\begin{tikzpicture}[y=1.7cm, tree box/.append style={minimum width=.95cm, minimum height=.8cm}]
\foreach \o in {2,1,0} \node[row label] at (-2.9,\o-2) {Ordinal $\o$};
\node[parent node] (a) at (4.15,0) {$2$};
\node[parent node] (b) at (1.12,-1) {$3$};
\node[parent node] (c) at (7.18,-1) {$7$};
\foreach \n in {4,5,6} \node[leaf node] (d\n) at (1.12*\n-4.48,-2) {$\n$};
\foreach \n in {8,...,14} \node[leaf node] (d\n) at (1.12*\n-5.14,-2) {$\n$};
\treeedges{a}{b,c}
\treeedges{b}{d4,d5,d6}
\treeedges{c}{d8,d9,d10,d11,d12,d13,d14}
\end{tikzpicture}
\caption{A $2$-descent tree. The marks $\ell(u)$ are written inside the nodes and the ordinals $o(u)$ on the left. The nodes marked $2$, $3$ and $7$ have two, three and seven children, respectively.}\label{desctree}
\end{figure}

We shall also need to change the sequences used in (\ref{ordinals}). Let $\gamma$ be a countable ordinal, and for each ordinal $0<\zeta\le\gamma$ let $(\zeta\langle n\rangle)_{n\in\N}$ be a sequence of ordinals smaller than $\zeta$ such that
\begin{equation}\label{fund}
\mbox{if }\eta<\zeta\mbox{ then }\zeta\langle n\rangle\ge\eta\mbox{ for all but finitely many }n.
\end{equation}
The sequences $(\zeta[n])$ fixed above have this property. In the rest of this section we consider descent trees $(U,\ell)$ with $o(\emptyset)=\gamma$ and with $o(u\cat h)=o(u)\langle\ell(u)\rangle$ in (\ref{ordinals}). Denote by $\DD$ the family of all the sets of marks $\ell(U)$ of these trees.

We can recover the tree from its marks. Start with the unmarked root of ordinal $\gamma$. Use the elements of a finite set $F$ in increasing order. Give the next mark $n$ to the first unmarked node $v$ and, if $o(v)>0$, add $n$ children of ordinal $o(v)\langle n\rangle$. The unmarked nodes are leaves, which we call \emph{free leaves}, and follow all marked nodes in the lexicographic order. Thus as long as a free leaf remains, any integer larger than the last mark may be used next. Write $U_F$ for the resulting tree if we can use all of $F$.

\begin{lemma}\label{descfront}
The family $\DD$ is a front on $\N$, and each $F\in\DD$ determines its descent tree $U_F$ uniquely. Whenever $U_F$ is defined, it can be completed using an initial segment of any infinite set $L$ with $\min L>\max F$.
\end{lemma}

\begin{proof}
In a descent tree the marks in increasing order give exactly the construction above. Conversely, $F$ is in $\DD$ precisely when $U_F$ is defined and has no free leaves. In that case no proper end extension of $F$ belongs to $\DD$.

Suppose we could continue from $U_F$ using all the elements of $L$. The union of the successive trees would be infinite and finitely branching. By K\"onig's lemma it would have an infinite branch, along which the ordinals would be strictly decreasing. Thus we finish after finitely many marks. Taking $F=\emptyset$ proves the remaining assertion about the front.
\end{proof}

\section{A finite combinatorial lemma}\label{finitepart}

Let $m_1<\dots<m_p$ be positive integers and attach to each $m_i$ a positive integer $k_i$. We would like to place the $m_i$, in order, on the leaves of a plane tree so that the depth of the leaf carrying $m_i$ is at most $k_i$. We also want a bound on the number of children of each node, since we shall apply the estimate (\ref{dualest}) at each nonleaf. If this cannot be done, we can use some of the $m_i$ to mark all the nodes of a tree in which the depths of the leaves are prescribed exactly.

\begin{lemma}\label{finite}
Let $m_1<\dots<m_p$ and $k_1,\dots,k_p$ be positive integers. Then at least one of the following holds.
\begin{enumerate}
\item There is a plane tree $S$ with leaves $v_1<\dots<v_p$ such that for each $i$,
$$
\abs{v_i}\le k_i\qquad\mbox{and}\qquad
\deg(u)\le 2m_i\quad\mbox{whenever }u\sqsubset v_i.
$$
\item There is a marked tree $(S,\ell)$, $S\ne\{\emptyset\}$, with all its marks in $\{m_1,\dots,m_p\}$, such that $\deg(u)=\ell(u)$ at each nonleaf $u$ and $\abs v=k_i$ at each leaf $v$ with $\ell(v)=m_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the assertion for any nonempty interval of the list $((m_i,k_i))_{i=1}^p$, allowing the root to be at any depth $j\ge0$. Thus the depth of a leaf $v$ is now $j+\abs v$ in both (i) and (ii). We require that all the $k_i$ in the interval be at least $j$, and in (ii) we allow the tree consisting of the root alone. If some $k_i=j$, the root with mark $m_i$ gives (ii). For $j=0$ this cannot happen, so the original assertion follows from this one.

We proceed by induction on the length of the interval, for all $j$ simultaneously. For an interval of length one a single leaf gives (i). Suppose then that the interval has at least two entries and that all its $k_i$ are larger than $j$. Let $n$ be the first $m_i$ in the interval and set aside the first pair.

Of the remaining entries take the shortest nonempty initial interval $y_1$ for which (ii) holds at depth $j+1$, if there is one. Repeat this with what remains, until we have obtained $n$ intervals or can go no further.

If we have $n$ intervals, attach the corresponding trees, in order, to a new root with mark $n$. The marks in each tree are larger than $n$ and precede all the marks in the next tree. The depths of the leaves, counted from depth $j$, are unchanged. Thus we have (ii).

Suppose that we have obtained $r<n$ intervals $y_1,\dots,y_r$. Delete the last entry of each $y_h$ and denote the resulting interval by $y'_h$. By minimality, (ii) fails at depth $j+1$ for each nonempty $y'_h$. It also fails for the remaining interval after $y_r$, if nonempty. When $r=0$ the remaining interval consists of all the entries after the first one. By the induction hypothesis we have (i) at depth $j+1$ for each of these nonempty intervals.

To form the tree in (i), start with a single leaf for the first entry. For $h=1,\dots,r$ take the tree for $y'_h$ if $y'_h$ is nonempty, followed by a single leaf for the last entry of $y_h$. Finally take the tree for the remaining interval, if any. Attach all these trees in order to a common root. Each of the single leaves has depth $j+1$, which is at most the corresponding $k_i$. The degree of the root is at most
$$
1+2r+1\le2n\le2m_i
$$
for every $m_i$ in the interval. The other degree bounds follow from the induction hypothesis. This proves (i).
\end{proof}

For example, take $((2,2),(3,2),(4,1),(5,2),(6,2),\dots,(10,2))$. Set aside $(2,2)$. For the first interval $((3,2),(4,1))$ take a single leaf marked $4$. For the second take a root marked $5$ with five leaves marked $6,\dots,10$. Attaching these trees to a root marked $2$ gives (ii). The mark $3$ is unused.

The factor $2$ in Lemma~\ref{finite} is best possible. Indeed, let $p=2n$ and put
$$
m_i=n+i-1\quad(1\le i\le 2n),\qquad
k_{2j-1}=1,\quad k_{2j}=2\quad(1\le j\le n).
$$
In (ii) the root would have at least $n$ children. If one of them were a nonleaf, its mark would be at least $n+1$, and we would need at least $1+n+(n+1)$ distinct marks. Thus all the children of the root would be leaves. However, only $n-1$ of the marks strictly larger than $m_1$ correspond to $k_i=1$, so (ii) fails.

In (i) each $v_{2j-1}$ must be a child of the root. Since the leaves of each subtree are consecutive and any two even-indexed leaves are separated by an odd-indexed one, the $n$ even-indexed leaves must belong to subtrees rooted at $n$ other children of the root. Thus the degree of the root is $2n=2m_1$.

\section{Selecting nodes in a descent tree}\label{embed}

Fix a countable ordinal $\alpha\ge1$. Denote by $\DD_\alpha$ the front of sets of marks of $\alpha$-descent trees, with the sequences $(\xi[n])$ fixed in Section~\ref{prelim}. For a countable ordinal $\beta$ we use the following sequences up to $\beta+\alpha$,
$$
 (\beta+\xi)\langle n\rangle=\beta+\xi[n]\quad(0<\xi\le\alpha),
 \qquad \xi\langle n\rangle=\xi[n]\quad(0<\xi\le\beta).
$$
Since ordinal addition is strictly increasing and continuous in the right argument, these sequences satisfy (\ref{fund}). For $0<\zeta\le\alpha$ the descent trees obtained by starting at $\beta+\zeta$ and using these sequences will be called \emph{$(\beta,\zeta)$-descent trees}. Denote the corresponding front by $\DD_{\beta,\zeta}$. We give each node a sign, putting
$$
 \sigma(\emptyset)=1,\qquad \sigma(u\cat h)=(-1)^{h-1}.
$$
Thus the sign of a child depends only on its position among the children of its parent.

In the application we shall use only the nodes of ordinal at most $\beta$. We want to know which marks can be lost, before we choose $\beta$. Recall that a family of finite sets is \emph{hereditary} if it contains all subsets of each of its members. We identify subsets of $\N$ with their characteristic functions in $\{0,1\}^{\N}$.

\begin{lemma}\label{mask}
The family $\mathcal A_\alpha=\{F:F\subseteq A\text{ for some } A\in\DD_\alpha\}$ is compact and hereditary. In every $(\beta,\alpha)$-descent tree $(U,\ell)$ we have
$$
             \{\ell(u):u\in U,\ o(u)>\beta\}\in\mathcal A_\alpha .
$$
\end{lemma}

\begin{proof}
Let $\TT$ be the tree of initial segments of members of $\DD_\alpha$. An infinite branch would have an initial segment in the front, which cannot be extended in $\TT$. Thus $\TT$ is well founded. It is also compact, since a finite limit belongs to $\TT$ by agreement through its maximum, and an infinite limit would give a branch. Now $\mathcal A_\alpha$ is the first projection of the closed subset
$$
    \{(F,A)\in\{0,1\}^{\N}\times\TT:F\subseteq A\}
$$
of a compact space. Heredity is immediate.

Each branch reaches $\beta$, since the ordinals strictly decrease and cannot pass from above $\beta$ to below it in one step. Cut each branch at its first node of ordinal $\beta$, keeping this node and its mark. Replacing $\beta+\xi$ by $\xi$ in the resulting tree gives an $\alpha$-descent tree containing all the marks in question.
\end{proof}

For $\alpha=1$ only the root is omitted. For $\alpha=2$ we omit the root and its children (see Figure~\ref{figcut}). For a limit ordinal the number of levels above the cut may be arbitrarily large.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.49cm,y=1.12cm,tree box/.append style={minimum width=.91cm,minimum height=.65cm}]
\node[parent node] (r) at (3.2,0) {$2$};
\node[parent node] (a) at (1,-1.12) {$3$};
\node[parent node] (b) at (5.35,-1.12) {$39$};
\treeedges{r}{a,b}
\foreach \x/\s/\j/\parnode in {0/4/1/a,1/9/2/a,2/19/3/a,3.7/40/4/b,4.8/81/5/b,7/d/6/b}{
\node[leaf node] (v\j) at (\x,-2.24) {$\s$};
\draw[edgeline,line width=.6pt] (\parnode.south)--(v\j.north);
\draw[leafline,fill=leaffill,line width=.45pt] (v\j.south)--(\x-.31,-3.18)--(\x+.31,-3.18)--cycle;}
\node[text=nodetext] at (5.9,-2.24) {$\cdots$};
\foreach \y/\h in {0/3,-1.12/2,-2.24/1,-3.14/0}{
\node[row label,anchor=east] at (-.54,\y) {Ordinal $\h$};}
\end{tikzpicture}
\caption{A $(1,2)$-descent tree with consecutive marks starting at $2$. Each triangle represents the children of the node above it. Removing the triangles leaves a $2$-descent tree. Only $2,3,39$ are omitted. The marks $4,9,19,40,81,\ldots,d$ at the cut are retained.}
\label{figcut}
\end{figure}

We shall select nodes with prescribed depths and signs. The integers $n_i$ must be chosen before the plane tree $G$ is given.

Let $\CC$ be a well-founded tree of increasing sequences in $\N$ such that every nonmaximal $s$ has all sufficiently large successors. Fix an integer $p(s)\ge1$ for each such $s$. For a maximal $c=(n_1,\dots,n_k)$ let $p_i$ be the value of $p$ on the initial segment of length $i-1$.

\begin{lemma}\label{embedding}
There is a countable ordinal $\beta$ such that for disjoint infinite $P,Q\subseteq\N$ we can choose a maximal $c=(n_1,\dots,n_k)$ in $\CC$, with $c\subseteq P$, having the following property.

Let $G\ne\{\emptyset\}$ be a plane tree with leaves $(v_i)_{i\in I}$ in increasing order, $I\subseteq\{1,\dots,k\}$. Suppose $\abs{v_i}\le p_i$ and $\deg_G(u)\le p_i$ whenever $i\in I$ and $u\sqsubset v_i$. Given signs $\epsilon_i$, $i\in I$, there is a $(\beta,\alpha)$-descent tree in which each $n_i$, $i\in I$, occurs at depth $\abs{v_i}$ with sign $\epsilon_i$, and all other marks belong to $Q$.
\end{lemma}

\begin{proof}
Put $B(s)=0$ at maximal nodes of $\CC$ and otherwise put
$$
 L(s)=\sup_{s\cat n\in\CC}B(s\cat n),\qquad B(s)=L(s)+p(s).
$$
These ordinals are countable. Take $\beta=B(\emptyset)$. Adding $p(s)$ on the right allows us to use up to $p(s)$ levels before the next prescribed mark.

Having chosen a nonmaximal initial segment $s$ of $c$, let $a=\max s$ and $p=p(s)$. Consider all the partial trees $U_F$ starting at $\beta+\alpha$ with $F\subseteq[1,a]$. In each consider every free leaf of ordinal at least $B(s)$. We describe the choices for which we must leave room above $a$.

First complete all earlier free leaves and their descendants, in order, taking the least available marks of $Q$ above $a$ and all previous marks. This takes finitely many steps by Lemma~\ref{descfront}. We may stop here, leaving the chosen leaf free. Otherwise give it the least available mark $d\in Q$ with $d\ge2p$ which leaves its children ordinal at least $L(s)+(p-1)$. Allow any of the children as the next choice and again fill in all earlier unused subtrees.

Continue for at most $p$ levels, allowing a stop after each filling. After $h<p$ levels the current ordinal is at least $L(s)+(p-h)$, so (\ref{fund}) allows us to leave the children ordinal at least $L(s)+(p-h-1)$. There are finitely many initial trees and free leaves, finitely many choices at each level, and the fillings are determined by these choices. Thus all the marks used have a common finite bound. Choose $n\in P$ above this bound and $a$ with $s\cat n\in\CC$. We eventually obtain a maximal $c$ by well-foundedness.

Now fix $G$ and the signs. Keep a list of nodes of $G$ whose images have been chosen but have not yet been marked. Initially only the root is on the list, with image the root. Before step $i$, with $s=(n_1,\dots,n_{i-1})$, the images are free leaves in the same order, of ordinal at least $B(s)$.

Skip $i$ if $i\notin I$. Otherwise follow the path from the first node on the list to $v_i$. At each nonleaf $u$ on this path mark its image $u'$ as above and replace $u$ on the list by all its children. Send its $j$-th child to child $2j-1$ or $2j$ of $u'$, choosing the required parity for each leaf, even one to be marked later. At most $p_i$ levels and $2p_i$ positions at each level are needed.

The intervening marks from $Q$ fit strictly between $n_{i-1}$ and $n_i$ (put $n_0=0$), even if we need only the filling. Give the image of $v_i$ the mark $n_i$ and remove $v_i$ from the list. Any children thus created are unused. Filling earlier subtrees leaves later images unchanged, and new images have ordinal at least $L(s)\ge B(s\cat n_i)$. This proves the induction, also when an index is skipped. Complete the tree from $Q$.

\end{proof}

\medskip
\noindent\textbf{A family of rank $\alpha$.}
We shall also use Lemma~\ref{finite} to construct a marked tree whose marks are chosen from a given list. Starting at $\alpha$ we want the ordinal to be positive at every node, including the leaves. Since some entries of the list may be skipped, we have to consider subsequences.

Let $m_1<m_2<\dots$ be positive integers. For $E\in\fin\N$ let $O(E)$ consist of the ordinals obtained by starting at $\alpha$ and applying $\xi\mapsto\xi[m_i]$ along any subsequence of $(m_i)_{i\in E}$ in order, stopping at zero. We include the empty subsequence, which gives $\alpha$. Put $d(E)=\min O(E)$ and
$$
 \mathcal L_\alpha=\{\emptyset\}\cup
 \{E\in\fin\N:E\ne\emptyset,\ d(E\setminus\{\max E\})>0\}.
$$
We omit the last index because the ordinal at a node is determined by the marks of its proper ancestors. In particular, if all the marks of a tree belong to $\{m_i:i\in E\}$ with $E\in\mathcal L_\alpha$, then every node has positive ordinal. For example, when $\alpha=\omega$ and $\omega[n]=n$, a nonempty $E$ belongs to $\mathcal L_\omega$ if and only if $\abs E\le m_{\min E}+1$.

\begin{lemma}\label{allowed}
The family $\mathcal L_\alpha$ is hereditary and well founded, and $r_{\mathcal L_\alpha}(E)=d(E)$ for every $E\in\mathcal L_\alpha$. In particular $\rk(\mathcal L_\alpha)=\alpha$.
\end{lemma}

\begin{proof}
Heredity follows since for a subset we test fewer subsequences. A member $E$ with $d(E)=0$ is terminal. Otherwise every $j>\max E$ gives a successor, and
$$
 d(E\cup\{j\})=\min_{\xi\in O(E)}\xi[m_j]<d(E).
$$
Indeed, the new value $d(E)[m_j]$ is smaller than all the old values. This proves well-foundedness. For any $\lambda<d(E)$, the minimum is at least $\lambda$ for all sufficiently large $j$, since $O(E)$ is finite. Thus
$$
 \sup_{j>\max E}\big(d(E\cup\{j\})+1\big)=d(E)\qquad\text{if }d(E)>0.
$$
The assertion follows by induction.
\end{proof}

It follows that for every well-founded tree $\cF\subseteq\fin\N$ of rank less than $\alpha$ there are $i_1<i_2<\dots$ such that $\{i_j:j\in E\}\in\mathcal L_\alpha$ for every $E\in\cF$. Indeed, writing $I(E)=\{i_j:j\in E\}$, require also that $d(I(E))\ge r_\cF(E)$. This holds at the root. At step $j$ there are only finitely many $E\in\cF$ with $\max E=j$. For each such $E$ its immediate predecessor $E'$ satisfies $d(I(E'))\ge r_\cF(E')>r_\cF(E)$. By the proof of the lemma both requirements are satisfied for all sufficiently large $i_j$.

\section{The spaces $T_\theta$ and the lower estimate}\label{tsir}

For the rest of the paper we fix $0<\theta<1$. We denote by $c_{00}$ the space of the finitely supported sequences of real numbers, by $(e_i)$ its unit vector basis, and by $(e_i^*)$ the biorthogonal functionals. For $E,F\subseteq\N$ we write $E<F$ if every element of $E$ is smaller than every element of $F$. We write $E_1<E_2<\cdots$ when $E_i<E_j$ for all $i<j$. Thus empty sets may simply be omitted. We say that vectors $x_1,x_2,\dots$ are \emph{successive}, and write $x_1<x_2<\cdots$, if $\supp x_1<\supp x_2<\cdots$. The restriction of $x$ to $E$ is denoted by $Ex$. The same terminology is used for functionals.

Let $K$ be the smallest set of finitely supported functionals that contains $\pm e_i^*$ for all $i\in\N$ and such that
$$
\theta(f_1+\dots+f_l)\in K\ \mbox{ whenever }l\in\N,\ f_1<\dots<f_l\mbox{ are in }K\mbox{ and }l\le\min\supp f_1.
$$
The space $T_\theta$ is the completion of $c_{00}$ with respect to the norm $\norm x=\sup\{f(x):f\in K\}$. It is easy to see that this norm satisfies
\begin{equation}\label{implicit}
\norm x=\max\Big\{\norm x_\infty,\ \theta\sup\sum_{h=1}^l\norm{E_hx}\Big\},\qquad x\in c_{00},
\end{equation}
where the supremum is taken over all $l\in\N$ and all finite nonempty sets $E_1<\dots<E_l$ with $l\le\min E_1$. For each such list, the inequality $\theta\sum_h\norm{E_hx}\le\norm x$ extends to all $x\in T_\theta$ by density. For $\theta=1/2$ formula (\ref{implicit}) gives the definition of $T$ from \cite{FJ74}. It is well known that $T_\theta$ is reflexive and that $(e_i)$ is a $1$-unconditional basis of $T_\theta$ (see \cite{CS89} and \cite{AD97}). Hence $(e_i^*)$ is a $1$-unconditional basis of $T_\theta^*$, and $T_\theta^*$ does not contain $c_0$.

It follows by induction that a functional $f$ belongs to $K$ if and only if there exist a plane tree $G$ with leaves $v_1<\dots<v_p$, integers $i_1<\dots<i_p$ and signs $\veps_1,\dots,\veps_p$ such that
\begin{equation}\label{analysis}
f=\sum_{h=1}^p\veps_h\theta^{\abs{v_h}}e_{i_h}^*\ \mbox{ and }\ \deg(u)\le\min\{i_h:u\sqsubseteq v_h\}\mbox{ for all }u\in G.
\end{equation}
Such a tree $G$ is called a \emph{tree-analysis} of $f$ (see \cite{AD97}). By changing the signs, and by removing some of the leaves, together with the nodes that are not followed by any of the other leaves, and renumbering the children of the remaining nodes, we see that $K$ is closed under changes of signs, and that the nonzero restrictions of the elements of $K$ belong to $K$.

If $v_1<\dots<v_l$ are nonzero, finitely supported elements of $T_\theta^*$ and $l\le\min\supp v_1$, then
\begin{equation}\label{dualest}
\dnorm{v_1+\dots+v_l}\le\theta^{-1}\max_{1\le h\le l}\dnorm{v_h}.
\end{equation}
Indeed, if $\norm x\le1$ and $E_h=\supp v_h$, then $\sum_hv_h(x)\le\max_h\dnorm{v_h}\sum_h\norm{E_hx}\le\theta^{-1}\max_h\dnorm{v_h}$ by (\ref{implicit}). By using this estimate several times we obtain the following lemma.

\begin{lemma}\label{treenorm}
Let $S$ be a plane tree with leaves $v_1<\dots<v_p$, and let $z_1<\dots<z_p$ be finitely supported elements of $T_\theta^*$ with $\dnorm{z_h}\le1$ for all $h$. Suppose that $\deg(u)\le\min\supp z_h$ whenever $u\in S$, $u\sqsubset v_h$ and $z_h\ne0$. Then
$$
\Dnorm{\sum_{h=1}^p\theta^{\abs{v_h}}z_h}\le1.
$$
\end{lemma}

\begin{proof}
For $u\in S$ put $x_u=\sum\theta^{\abs{v_h}-\abs u}z_h$, where the sum is taken over all $h$ with $u\sqsubseteq v_h$. If $u$ is not a leaf and $x_u\ne0$, then $x_u=\theta\sum_{i=1}^{\deg(u)}x_{u\cat i}$, the nonzero vectors among $x_{u\cat1},x_{u\cat2},\dots$ are successive, and there are at most $\deg(u)\le\min\supp x_u$ of them. From (\ref{dualest}) it follows that $\dnorm{x_u}\le\max_i\dnorm{x_{u\cat i}}$. By starting with the leaves we obtain that $\dnorm{x_\emptyset}\le1$.
\end{proof}

The following form of Lemma~\ref{finite} will be useful. The choice of endpoints in the second assertion is important when we apply it in Section~\ref{proof}.

\begin{lemma}\label{blocking}
Let $w_1<\dots<w_p$ be nonzero finitely supported elements of $T_\theta^*$ with $\dnorm{w_i}\le1$, and $m_1<\dots<m_p$ positive integers with $2m_i\le\min\supp w_i$. Let $x=\sum_{i=1}^p a_iw_i$. If $\max_i\abs{a_i}\le1$ and $\dnorm x>\theta^{-1}$, there is a marked tree $(S,\ell)$, $S\ne\{\emptyset\}$, with marks in $\{m_i:a_i\ne0\}$, such that $\deg(u)=\ell(u)$ at each nonleaf and
\begin{equation}\label{labels}
 \theta^{\abs v}<\abs{a_i}\le\theta^{\abs v-1}
       \qquad\mbox{at each leaf }v\mbox{ marked }m_i .
\end{equation}
If $\max_i\abs{a_i}<1$ and $\dnorm x\ge\theta^{-1}$, the same conclusion holds with $\theta^{\abs v}\le\abs{a_i}<\theta^{\abs v-1}$ in (\ref{labels}).
\end{lemma}

\begin{proof}
Omit the zero coefficients. For each remaining $i$ choose $k_i$ with $\theta^{k_i}<\abs{a_i}\le\theta^{k_i-1}$ in the first case and $\theta^{k_i}\le\abs{a_i}<\theta^{k_i-1}$ in the second. In both cases $k_i\ge1$. Apply Lemma~\ref{finite} to $(m_i,k_i)$. In alternative (i) let $h_i\le k_i$ be the depth of the leaf corresponding to $m_i$. Its ancestor degrees are at most $2m_i\le\min\supp w_i$. By homogeneity, Lemma~\ref{treenorm} gives
$$
 \theta\dnorm x
 =\Dnorm{\sum_i\theta^{h_i}\big(\theta^{1-h_i}a_iw_i\big)}
 \le\max_i\theta^{1-h_i}\abs{a_i}.
$$
The right hand side is at most one in the first case and strictly less than one in the second. Both give a contradiction. Thus (ii) holds, as required.
\end{proof}

We now turn to the lower estimate for $D(W)$. The norms $q_k$ mentioned in the introduction are the duals of the following norms on $T_\theta$. For $m\in\N$ and $x\in T_\theta$ put
$$
\abs x_m=\sup\sum_{h=1}^m\norm{E_hx},
$$
where the supremum is taken over all finite sets $E_1<\dots<E_m$, some of them possibly empty. Clearly these are equivalent norms on $T_\theta$. They are non-decreasing in $m$ and, by (\ref{implicit}),
\begin{equation}\label{mnorm}
\norm x\le\abs x_m\le m\norm x,\ \mbox{ and }\ \abs x_m\le\theta^{-1}\norm x\mbox{ if }x\in c_{00}\mbox{ and }m\le\min\supp x.
\end{equation}

\begin{lemma}\label{head}
Let $f\in K$, $x\in c_{00}$ and $m\in\N$ with $\min\supp f\le m<\min\supp x$. Then $\abs{f(x)}\le\theta\abs x_m$.
\end{lemma}

\begin{proof}
If $f=\pm e_i^*$ then $i\le m$ and $f(x)=0$. Otherwise $f=\theta(f_1+\dots+f_l)$ with $f_1<\dots<f_l$ in $K$ and $l\le\min\supp f_1\le m$. If $E_h=\supp f_h$ then $\abs{f(x)}\le\theta\sum_{h=1}^l\norm{E_hx}\le\theta\abs x_m$.
\end{proof}

A \emph{block subspace} of $T_\theta^*$ is the closed linear span of an infinite sequence of nonzero, finitely supported, successive elements of $T_\theta^*$. If $V$ is a block subspace, a block subspace of $V$ is the closed span of an infinite sequence of nonzero, finitely supported, successive elements of $V$. The next lemma is well known.

\begin{lemma}\label{pert}
Let $W$ be an infinite dimensional subspace of $T_\theta^*$ and let $\tau>0$. There exist a block subspace $V$ of $T_\theta^*$ and a linear operator $\Phi\colon V\to W$ such that $\dnorm{\Phi x-x}\le\tau\dnorm x$ for all $x\in V$.
\end{lemma}

\begin{proof}
For every $n$ there is $w\in W$ with $\dnorm w=1$ and $w(e_i)=0$ for all $i\le n$. Hence we can choose inductively $w_j\in W$ with $\dnorm{w_j}=1$ and finitely supported successive elements $u_j$ of $T_\theta^*$ with $\dnorm{u_j}=1$ and $\dnorm{w_j-u_j}\le2^{-j}\tau$. Let $V$ be the closed span of $(u_j)$. If $x=\sum_ja_ju_j$ then $\abs{a_j}\le\dnorm x$, so we can put $\Phi x=\sum_ja_jw_j$, and the conclusion follows.
\end{proof}

We now find vectors on which the norms $\abs\cdot_m$ are almost equal to the original norm.

\begin{lemma}\label{flat}
Let $V$ be a block subspace of $T_\theta^*$, let $m,i_0\in\N$ and $0<\eta<1$. There exist finitely supported vectors $z\in V$ and $y\in T_\theta$, and a finite interval $J\subseteq\N$ with $\min J\ge i_0$, such that $\supp z\cup\supp y\subseteq J$ and
$$
\dnorm z=\norm y=1,\quad z(y)\ge1-\eta,\quad \abs y_m\le1+\eta.
$$
\end{lemma}

\begin{proof}
Fix $1<r<1+\eta$ and choose $k\ge2$ such that
$$
r\Big(1+\frac{m-1}k\Big)\le1+\eta.
$$
We claim that there exist $k$ successive finitely supported unit vectors $v_1,\dots,v_k$ in $V$, supported after $i_0$, with $\dnorm{\sum_{j=1}^k v_j}\le r$.

Otherwise choose $d$ such that $r^d>\theta^{-1}$, and start with $k^d$ successive finitely supported unit vectors in $V$ supported after $\max\{i_0,k^d\}$. Add them in successive groups of $k$ and normalize each sum. Repeat until a single unit vector remains. Since at each step the divisor is larger than $r$, the final vector is a linear combination of the original $k^d$ vectors with coefficients at most $r^{-d}$. By (\ref{dualest}) its norm is at most $\theta^{-1}r^{-d}<1$, a contradiction.

Let $I_j$ be the smallest interval containing $\supp v_j$, $1\le j\le k$, and choose unit vectors $y_j$ supported in $I_j$ with $v_j(y_j)=1$. Put
$$
v=\sum_{j=1}^k v_j,\qquad x=\frac1k\sum_{j=1}^k y_j.
$$
Then $v(x)=1$ and $1/r\le\norm x\le1$. For successive sets $E_1<\dots<E_m$ there are at most $k+m-1$ pairs $(h,j)$ with $E_h\cap I_j\ne\emptyset$. Indeed, in the order of these intersections neither index decreases and at least one increases at each step. Hence
$$
\sum_{h=1}^m\norm{E_hx}\le\frac1k\sum_{h,j}\norm{E_hy_j}
\le 1+\frac{m-1}k.
$$
Taking $z=v/\dnorm v$, $y=x/\norm x$ and $J$ the interval spanned by the $I_j$, we get $z(y)\ge1/r>1-\eta$ and $\abs y_m\le1+\eta$.
\end{proof}

For $k\in\N$ and $v\in T_\theta^*$ put
$$
q_k(v)=\sup\{v(x):x\in T_\theta,\ \abs x_k\le1\}.
$$
From (\ref{mnorm}) it follows that $k^{-1}\dnorm v\le q_k(v)\le\dnorm v$.

\begin{proposition}\label{lower}
If $W$ is an infinite dimensional subspace of $T_\theta^*$ and $k\in\N$, then
$$
d(W,q_k)=\theta^{-1}\big(1-(1-\theta)^k\big).
$$
In particular $D(W)\ge1/\theta$.
\end{proposition}

\begin{proof}
Let $Y$ be an infinite dimensional subspace of $W$ and let $0<\eta<1$. By Lemma \ref{pert} there exist a block subspace $V$ of $T_\theta^*$ and an operator $\Phi\colon V\to Y$ with $\dnorm{\Phi x-x}\le\eta\dnorm x$ for all $x\in V$. By using Lemma \ref{flat} we find successively intervals $J_1<\dots<J_k$ and, for $1\le i\le k$, vectors $z_i\in V$ and $y_i\in T_\theta$ with supports in $J_i$, such that $\dnorm{z_i}=\norm{y_i}=1$, $z_i(y_i)\ge1-\eta$, $\abs{y_1}_k\le1+\eta$, and $\abs{y_i}_{\max J_{i-1}}\le1+\eta$ if $i>1$.

We have that $q_k(z_1)\ge z_1(y_1)/\abs{y_1}_k\ge(1-\eta)/(1+\eta)$. Put $z=z_1+\dots+z_k$. If $\abs x_k\le1$ then $z(x)\le\sum_{i=1}^k\norm{J_ix}\le1$, so $q_k(z)\le1$. We estimate $\dnorm z$. Put $b_i=(1-\theta)^{k-i}$ for $1\le i\le k$. Easy calculations show that
$$
b_i+\theta\sum_{j=i+1}^kb_j=1\mbox{ for all }1\le i\le k,\ \mbox{ and }\ \sum_{i=1}^kb_i=\theta^{-1}\big(1-(1-\theta)^k\big).
$$
Let $y=\sum_{i=1}^kb_iy_i$. We show that $\norm y\le1+\eta$. Let $f\in K$ with $f(y)\ne0$. By replacing $f$ with a restriction we may assume that $\supp f\subseteq J_1\cup\dots\cup J_k$. Let $i$ be the least number such that $\supp f$ intersects $J_i$. If $j>i$ then $\min\supp f\le\max J_{j-1}<\min\supp y_j$, and from Lemma \ref{head} it follows that $\abs{f(y_j)}\le\theta\abs{y_j}_{\max J_{j-1}}\le\theta(1+\eta)$. Hence
$$
\abs{f(y)}\le b_i+\theta(1+\eta)\sum_{j=i+1}^kb_j\le1+\eta.
$$
Therefore
$$
\dnorm z\ge\frac{z(y)}{1+\eta}\ge\frac{1-\eta}{1+\eta}\sum_{i=1}^kb_i=\frac{1-\eta}{1+\eta}\,\theta^{-1}\big(1-(1-\theta)^k\big).
$$
The vectors $\Phi z_1$ and $\Phi z$ belong to $Y$. Since $q_k\le\dnorm\cdot$ and $\dnorm z\le k$ we have that
$$
\frac{q_k(\Phi z_1)}{\dnorm{\Phi z_1}}\cdot\frac{\dnorm{\Phi z}}{q_k(\Phi z)}\ge\frac{\frac{1-\eta}{1+\eta}-\eta}{1+\eta}\cdot\frac{(1-\eta)\dnorm z}{1+\eta k}.
$$
For sufficiently small $\eta$ we may substitute the preceding lower estimate for $\dnorm z$ on the right. Letting $\eta\downarrow0$ gives the lower bound $\theta^{-1}(1-(1-\theta)^k)$. Since $Y$ was arbitrary, this proves the lower estimate for $d(W,q_k)$.

For the reverse inequality put $B_k=\theta^{-1}(1-(1-\theta)^k)$. Since $q_k\le\dnorm\cdot$, it suffices to find, for each $\veps>0$, an infinite dimensional subspace of $W$ on which $q_k\ge(B_k^{-1}-\veps)\dnorm\cdot$.

Fix $0<\eta<\theta$ and choose an integer $N>\max\{k,1/\theta\}/\eta$. We first show that
$$
\abs y_k\le(1+\eta)B_k
$$
whenever $y$ is finitely supported after $2N$, $\norm y\le1$ and $\norm y_\infty\le\eta$. Let $E_1<\dots<E_k$ and put $c_i=\norm{E_i y}$. By intersecting the sets $E_i$ with $\supp y$ we may assume that they are contained in $\supp y$. We claim that
$$
c_i+\theta\sum_{j=i+1}^k c_j\le1+\eta\qquad(1\le i\le k).
$$
If $c_i\le\eta$, this follows from (\ref{implicit}) applied to the nonempty sets $E_j$ with $j>i$. Otherwise, since $\norm{E_i y}_\infty\le\eta$ and $E_i$ is finite, by (\ref{implicit}) there exist nonempty sets $F_1<\dots<F_r$ contained in $E_i$ such that $r\le\min F_1$ and
$$
c_i=\theta\sum_{h=1}^r\norm{F_hy}.
$$
If $r\le N$, we may append the nonempty sets $E_j$ with $j>i$, since $r+k\le2N<\min F_1$. If $r>N$, we first discard the $k$ sets $F_h$ for which $\norm{F_hy}$ is smallest. The discarded terms contribute at most $kc_i/r<\eta$ to $c_i$. We may now append the nonempty sets $E_j$ with $j>i$, since the total number of sets is at most $r$. In either case the claim follows from (\ref{implicit}).

Putting $s_i=\sum_{j=i}^k c_j$ and $s_{k+1}=0$, we obtain $s_i\le1+\eta+(1-\theta)s_{i+1}$. Thus
$$
\sum_{i=1}^k\norm{E_i y}=s_1\le(1+\eta)\sum_{i=0}^{k-1}(1-\theta)^i=(1+\eta)B_k,
$$
which proves the estimate for $\abs y_k$.

Choose $V$ and $\Phi\colon V\to W$ as in Lemma \ref{pert} with $\tau=\eta$. Passing to a block subspace of $V$ supported after $2N$, we may assume that $\norm v_\infty\le\eta$ for every unit vector $v\in V$. Indeed, the partial sums of any normalized block sequence in $V$ are unbounded, since otherwise by unconditionality the sequence would be equivalent to the unit vector basis of $c_0$. Take successive sums of norm greater than $1/\eta$ and normalize them. Each of the resulting vectors has all its coordinates of modulus at most $\eta$, and by $1$-unconditionality the same holds for every unit vector in their closed linear span.

Let $v$ be a finitely supported unit vector in $V$ and take a unit vector $x\in T_\theta$ supported on $\supp v$ with $v(x)=1$. Delete the coordinates of $x$ of modulus greater than $\eta$ and denote the resulting vector by $y$. There are fewer than $N$ such coordinates, since applying (\ref{implicit}) to any $N$ of the corresponding singletons would give $\norm x>\theta N\eta>1$. Applying (\ref{implicit}) to all the deleted coordinates we see that the sum of their moduli is at most $1/\theta$. Since $\norm v_\infty\le\eta$, we have $v(y)\ge1-\eta/\theta$. By the estimate for $\abs y_k$ it follows that
$$
q_k(v)\ge\frac{1-\eta/\theta}{(1+\eta)B_k}.
$$
By density this holds for every unit vector $v\in V$. Since $q_k(\Phi v-v)\le\dnorm{\Phi v-v}\le\eta$ and $\dnorm{\Phi v}\le1+\eta$, for sufficiently small $\eta$ we have
$$
\frac1{1+\eta}\Big(\frac{1-\eta/\theta}{(1+\eta)B_k}-\eta\Big)
\le\frac{q_k(u)}{\dnorm u}\le1\qquad(0\ne u\in\Phi V).
$$
Since $\Phi V$ is an infinite dimensional subspace of $W$, letting $\eta\downarrow0$ gives $d(W,q_k)\le B_k$. Finally, letting $k\to\infty$ we obtain $D(W)\ge1/\theta$.
\end{proof}

\section{An estimate for compact hereditary families}\label{averages}

In proving the upper estimate for $D(W)$ we shall have to omit from a sum the terms indexed by a member of $\mathcal A_\alpha$. We do not know in advance which member will occur. We first prove an estimate for arbitrary compact hereditary families.

Let $(u_i)$ be a normalized block sequence in $T_\theta^*$ and let $p_1<p_2<\dots$ be positive integers. For $F\subseteq\N$ write
$$
 P_F\Big(\sum_i a_i u_i\Big)=\sum_{i\in F}a_i u_i,\qquad
 P_F\Big(\sum_i b_i e_{p_i}\Big)=\sum_{i\in F}b_i e_{p_i}.
$$
Both projections are contractive. We assume no relation between $(u_i)$ and $(e_{p_i})$. We denote closed linear spans by square brackets.

\begin{lemma}\label{delete}
Let $U$ be a block subspace of $[u_i]$, let $\mathcal H$ be a nonempty compact hereditary family of finite subsets of $\N$ and let $0<\veps<1$. There exists a block subspace $W$ of $U$ such that for every $b\in[e_{p_i}]$ with $\norm b\le1$ there is $E\subseteq\N$ satisfying
\begin{equation}\label{cost}
 \norm{P_E|_W}\le\veps,\qquad
 \sup_{F\in\mathcal H}\norm{P_{F\setminus E}b}\le\veps .
\end{equation}
The first norm is the operator norm from $W$ into $[u_i]$.
\end{lemma}

\begin{proof}
We proceed by induction on the rank of $\mathcal H$ as a tree. Indeed, an infinite branch would have an infinite union in $\mathcal H$ by compactness. At rank zero take $W=U$ and $E=\emptyset$. Otherwise, for $m\ge0$ put
$$
 \mathcal H_m=\{\emptyset\}\cup
 \{F\setminus[1,m]:F\in\mathcal H,\ \min F\le m\}.
$$
This is a compact hereditary family of smaller rank. To see this, for each $i\le m$ with $\{i\}\in\mathcal H$ consider
$$
 \{A\in\fin{\N}:\min A>m,\ \{i\}\cup A\in\mathcal H\}.
$$
These families are compact and hereditary, and have rank at most $r_{\mathcal H}(\{i\})$. Their union, together with $\{\emptyset\}$, is $\mathcal H_m$ by heredity. The rank of a finite union of well-founded trees is the maximum of their ranks. Indeed, at each node the rank in the union is the maximum of its ranks in the trees containing it, as follows by induction from the immediate successors.

Put $m_0=0$ and $\veps_j=2^{-j-1}\veps$ for $j\ge1$. Having chosen $m_{j-1}$, apply the induction hypothesis to $\mathcal H_{m_{j-1}}$ with error $\veps_j$ in a block tail of $U$ supported on the indices $i>m_{j-1}$ of $(u_i)$. Take a finitely supported unit vector $v_j$ in the resulting subspace. Let $m_j$ be the last index of $(u_i)$ used in $v_j$, and put $I_j=(m_{j-1},m_j]\cap\N$. Thus the $I_j$ partition $\N$ and $P_{I_j}v_j=v_j$.

Choose an integer $r>2/(\theta\veps)$. As in the proof of Proposition~\ref{lower}, take successive finite sums of the $v_j$ of norm greater than $(2r+1)/\veps$ and normalize them. Let $W$ be their closed linear span. For every $w=\sum_j c_jv_j$ in $W$ we have
\begin{equation}\label{smallcoeff}
             \sup_j\abs{c_j}\le\frac{\veps}{2r+1}\dnorm w.
\end{equation}
Indeed, the coefficient of each normalized sum is bounded by $\dnorm w$, by projecting onto its range.

Fix $b\in[e_{p_i}]$ with $\norm b\le1$. For each $j$ use the choice of $v_j$ with $P_{I_j}b$ and intersect the resulting set with $I_j$. This gives $E_j\subseteq I_j$ such that $\dnorm{P_{E_j}v_j}\le\veps_j$ and
$$
 \norm{P_{(F\cap I_j)\setminus E_j}b}\le\veps_j
 \quad\text{if } F\in\mathcal H,\ \min F\le m_{j-1},
$$
since then $F\cap I_j\in\mathcal H_{m_{j-1}}$.

Let $J=\{j:\norm{P_{I_j}b}>\veps/2\}$. We have $\abs J<2r$. Otherwise the last $r$ of any $2r$ such intervals give successive sets of coordinates $\{p_i:i\in I_j\}$ starting after $r$, and (\ref{implicit}) gives $1\ge\norm b>\theta r\veps/2>1$. Put
$$
             E=\bigcup_{j\in J} I_j\ \cup\ \bigcup_{j\ge1}E_j .
$$
For nonempty $F\in\mathcal H$ let $\min F\in I_h$. The contribution to $P_{F\setminus E}b$ on $I_h$ has norm at most $\veps/2$, and that on each $I_j$, $j>h$, has norm at most $\veps_j$. This gives the second inequality in (\ref{cost}). For the same $E$ and every $w=\sum c_jv_j\in W$, (\ref{smallcoeff}) gives
$$
 \dnorm{P_Ew}\le\Big(\abs J+\sum_{j\ge1}\veps_j\Big)
                       \sup_j\abs{c_j}\le\veps\dnorm w.
$$
This proves the first inequality.
\end{proof}

Even for the family of sets of cardinality at most one, $E$ must be allowed to depend on $b$. Otherwise testing $b=e_{p_i}$ for every $i$ would give $E=\N$.

We also need a comparison of blocks with basis vectors. Estimates of this type are well known for $T$ (see \cite{CS89}).

\begin{lemma}\label{compare}
Let $p_1<p_2<\dots<p_n$ be positive integers and let $I_1<\dots<I_n$ be finite intervals such that $p_i<\min I_i$ for all $i$ and $p_{i+1}\ge3\max I_i$ for $1\le i<n$. Let $C>0$ and let $x_i\in T_\theta$ with $\supp x_i\subseteq I_i$ and $\norm{x_i}\le C$ for $1\le i\le n$, and with $\abs{x_i}_{\max I_{i-1}}\le C$ for $1<i\le n$. Then for all real numbers $a_1,\dots,a_n$ we have that
$$
\Norm{\sum_{i=1}^na_ix_i}\le C\Big(\max_i\abs{a_i}+\Norm{\sum_{i=1}^na_ie_{p_i}}\Big).
$$
\end{lemma}

\begin{proof}
For $f\in K$ supported on $\bigcup_i I_i$, let $D(f)$ be the set of all $i$ such that $\supp f$ meets $I_i$ and let $i(f)=\min D(f)$. We show by induction on the height of a tree-analysis of $f$ that
\begin{equation}\label{ind}
\sum_{i\in D(f)\setminus\{i(f)\}}\abs{a_if(x_i)}
\le C\Norm{\sum_{i\in D(f)\setminus\{i(f)\}}a_i e_{p_i}}.
\end{equation}
The estimate is clear for a single coordinate. Let $f=\theta\sum_{j=1}^l f_j$ as in the definition of $K$. Put $i_0=i(f)$ and
$$
B=\{i(f_j):1\le j\le l\},\qquad D_j=D(f_j)\setminus B.
$$
If $i\notin B$, at most one $f_j$ can meet $I_i$, since otherwise a later one would start there. No other $f_j$ can start strictly between two intervals met by a given one. Hence the nonempty $D_j$ and the singletons from $B\setminus\{i_0\}$ partition $D(f)\setminus\{i_0\}$ into successive sets.

For $i\in B\setminus\{i_0\}$ we have $\abs{f(x_i)}\le\theta C$. This is clear if $x_i=0$ and otherwise follows from Lemma~\ref{head} since $\min\supp f\le\max I_{i-1}$. On $D_j$ we have $f(x_i)=\theta f_j(x_i)$. Apply the induction hypothesis to $f_j$ with the coefficients outside $D_j$ set equal to zero. The left hand side of (\ref{ind}) is therefore at most
$$
C\theta\Big(\sum_{i\in B\setminus\{i_0\}}\abs{a_i}+
\sum_{j=1}^l\Norm{\sum_{i\in D_j}a_i e_{p_i}}\Big).
$$
If $D(f)=\{i_0\}$ there is nothing to prove. Otherwise the number of nonempty sets in this sum is at most $2l-1$, and the first coordinate used is at least $p_{i_0+1}\ge 3\max I_{i_0}\ge 3l$. Thus (\ref{implicit}) gives (\ref{ind}). Now add the term at $i(f)$, bounded by $C\max_i\abs{a_i}$, and take the supremum over $f$, using closure under nonzero restrictions.
\end{proof}

\section{Vectors associated to descent trees}\label{large}

In this section and the next let $V$ be a block subspace of $T_\theta^*$, $0<\delta<\theta/10$, and let $q$ be an equivalent norm on $V$ satisfying
\begin{equation}\label{q1}
 q(v)\le(1+\delta)\dnorm v\qquad(v\in V),
\end{equation}
\begin{equation}\label{q2}
 \sup\{q(v):v\in V',\ \dnorm v=1\}\ge1
 \qquad\text{for every block subspace }V'\text{ of }V.
\end{equation}
We shall see at the end of the proof of Theorem~\ref{main} how to reduce the general case to this one.

Put $\veps=\delta/10$. By Lemma~\ref{flat} we can choose successive finite intervals $J_n$ with $\min J_n\ge2n$, and $z_n\in V$, $y_n\in T_\theta$ supported in $J_n$, such that
\begin{equation}\label{pairs}
 \dnorm{z_n}=z_n(y_n)=1,\qquad \abs{y_n}_n\le1+\veps .
\end{equation}
Indeed, use the lemma with $m=n$ and $\eta$ so small that $(1+\eta)/(1-\eta)\le1+\veps$, and divide the primal vector by its pairing with $z_n$.

Fix now a countable ordinal $\alpha\ge1$. For a countable ordinal $\beta$, $0<\zeta\le\alpha$ and $R\in\DD_{\beta,\zeta}$, let $(U,\ell)$ be the corresponding $(\beta,\zeta)$-descent tree and put
\begin{equation}\label{zR}
 z_R=\sum_{u\in U,\,o(u)\le\beta}\sigma(u)\theta^{\abs u}z_{\ell(u)} .
\end{equation}
In writing $z_R$ we suppress $\beta$ and $\zeta$, which will be clear from the choice of the tree. In particular the root does not contribute.

We claim that $\dnorm{z_R}\le1$. For $u\in U$ let $t_u=\sigma(u)z_{\ell(u)}$ if $o(u)\le\beta$, and $t_u=0$ otherwise. Consider the sum over the strict descendants of $u$,
\begin{equation}\label{descendants}
 x_u=\sum_{u\sqsubset v}\theta^{\abs v-\abs u}t_v
     =\theta\sum_{h=1}^{\deg(u)}(t_{u\cat h}+x_{u\cat h}).
\end{equation}
At a leaf $x_u=0$. At a node marked $n$ there are at most $2n$ nonzero terms in the last sum, counting the two terms for each child separately. They are successive by the order of the marks, and each starts after $2n$ by the choice of the $J_j$. By (\ref{dualest}) and induction from the leaves, $\dnorm{x_u}\le1$. At the root we have $x_\emptyset=z_R$.

We want to choose $\beta$ so that, after passing to an infinite subset of $\N$, $q(z_R)$ is close to one for every $R$ from $\DD_{\beta,\alpha}$ on this subset. By Lemma~\ref{mask} the set of marks left out of (\ref{zR}) belongs to $\mathcal A_\alpha$, independently of $\beta$. We first find a single tree and a single functional for which we can afford to omit any member of $\mathcal A_\alpha$.

Choose $p_1\in\N$ so large that $2\sum_{j\ge p_1}\theta^j<\veps$. We consider finite or infinite sequences $(n_i)$ satisfying
\begin{equation}\label{spacing}
         n_i>p_i,\qquad p_{i+1}=3\max J_{n_i}.
\end{equation}
In particular, $p_i$ is determined before $n_i$ is chosen. We call a finite sequence $c=(n_1,\dots,n_k)$ satisfying (\ref{spacing}) \emph{successful} if there are a tree-analysis $G$ of a functional in $K$ with support $\{p_i:i\in I\}$, $I\subseteq\{1,\dots,k\}$, and a linear functional $f$ on $V$ dominated in modulus by $q$, such that for each $i\in I$ the depth $d_i$ of the leaf at $p_i$ is at most $p_i$ and
\begin{equation}\label{success}
 \sum_{\substack{i\in I\\ n_i\notin A}}\theta^{d_i}\abs{f(z_{n_i})}>1-\delta
                    \qquad(A\in\mathcal A_\alpha).
\end{equation}
Every integer can be the root mark of an $\alpha$-descent tree. Hence $\mathcal A_\alpha$ contains every singleton and $G$ must have at least two leaves.

\begin{proposition}\label{wellf}
Every infinite sequence satisfying (\ref{spacing}) has a successful initial segment.
\end{proposition}

\begin{proof}
Fix such a sequence, put $u_i=z_{n_i}$ and let
$$
          \mathcal H=\{F\in\fin\N:\{n_i:i\in F\}\in\mathcal A_\alpha\}.
$$
This family is hereditary and compact, being the inverse image of $\mathcal A_\alpha$ under the continuous map $F\mapsto\{n_i:i\in F\}$ on $\{0,1\}^{\N}$. In particular $F_A=\{i:n_i\in A\}$ belongs to $\mathcal H$ for every $A\in\mathcal A_\alpha$.

Apply Lemma~\ref{delete} to $U=[u_i]$, $(p_i)$, $\mathcal H$ and $\veps$. By (\ref{q2}) and density we can choose a finite sum $w=\sum_i a_i u_i$ in the resulting subspace $W$ with $\dnorm w=1$ and $q(w)>1-\veps$. Let $f$ be a linear functional on $V$ with $f(w)=q(w)$ and $\abs{f(v)}\le q(v)$ for all $v\in V$. Put
$$
           D=\{i:a_i\ne0\},\qquad b=\sum_{i\in D}f(u_i)e_{p_i}.
$$
To see that $\norm b\le1+\delta$, restrict any $g\in K$ to $\{p_i:i\in D\}$. If the restriction is nonzero, replace each signed coordinate functional at $p_i$ in its tree-analysis by $u_i$ with the same sign. The resulting vector $v$ has dual norm at most one by Lemma~\ref{treenorm}, since $p_i<\min J_{n_i}$. Thus $g(b)=f(v)\le1+\delta$ by (\ref{q1}).

Choose $E$ as in (\ref{cost}) for $b/(1+\delta)$ and put $b'=P_{D\setminus E}b$. Since $P_Ew\in [u_i]\subseteq V$, we have
\begin{equation}\label{after}
 f(w-P_Ew)>1-\veps-(1+\delta)\veps>1-3\veps,\qquad
 \sup_{F\in\mathcal H}\norm{P_F b'}\le2\veps .
\end{equation}
Since $\mathcal H$ contains every singleton, $\norm{b'}_\infty\le2\veps$. Put $y=\sum_{i\in D\setminus E} f(u_i)y_{n_i}$. By (\ref{pairs}), $w(y)=f(w-P_Ew)$. Applying Lemma~\ref{compare} on the intervals $J_{n_i}$, with zero coefficients where needed, we get
$$
 1-3\veps<\norm y\le (1+\veps)(2\veps+\norm{b'}).
$$
Indeed, $\max J_{n_{i-1}}\le p_i<n_i$ for $i>1$, so the required estimates follow from (\ref{pairs}). Consequently $\norm{b'}>1-6\veps$.

Choose $g\in K$ with $g(b')>1-7\veps$. Restrict $g$ to $\supp b'$ and change its signs to agree with $b'$ on the remaining coordinates. Its support may be a proper subset of $\supp b'$. In a tree-analysis of this restriction remove the leaves at $p_i$ of depth $d_i>p_i$, keeping all the edges on the paths to the remaining leaves. The loss is at most
$$
 (1+\delta)\sum_{d_i>p_i}\theta^{d_i}
 \le 2\sum_i\theta^{p_i}\le 2\sum_{j\ge p_1}\theta^j<\veps.
$$
Denote the remaining tree by $G$, its functional by $g_0\in K$ and the set of its leaf indices by $I$. For every $A\in\mathcal A_\alpha$, (\ref{after}) gives
$$
 \sum_{\substack{i\in I\\ n_i\notin A}}\theta^{d_i}\abs{f(u_i)}
   = g_0(b')-g_0(P_{F_A}b')
   > 1-8\veps-2\veps=1-\delta .
$$
Thus the initial segment ending at $\max D$ is successful.
\end{proof}

Let $\CC$ consist of the empty sequence and the finite sequences satisfying (\ref{spacing}) with no successful proper initial segment. By Proposition~\ref{wellf}, $\CC$ is well founded. Its maximal elements are precisely its successful members. At every other node all sufficiently large successors are allowed. Apply Lemma~\ref{embedding} with the integers $p_i$ from (\ref{spacing}) and fix the resulting ordinal $\beta$.

We give a direct proof of the following consequence of a result of L\'opez-Abad and Todorcevic \cite[Corollary~11, p.~259]{LT06}. We shall use it twice, first for the maximal elements of $\CC$ and then for the sets of marks of the descent trees.

\begin{lemma}\label{offdiag}
Let $\BB$ be a front on the infinite set $M\subseteq\N$, and for each $b\in\BB|M$ let $f_b$ be a linear functional on $V$ with $\abs{f_b(v)}\le q(v)$ for all $v\in V$. For every $\veps>0$ there exists an infinite set $N\subseteq M$ such that
$$
\sum_{n\in N\setminus b}\abs{f_b(z_n)}\le\veps\ \mbox{ for all }b\in\BB|N.
$$
\end{lemma}

\begin{proof}
We choose $n_1<n_2<\dots$ in $M$ by induction. At step $j$ put $A=\{n_1,\dots,n_{j-1}\}$ and let $L$ be the infinite subset of $M$ left for the remaining choices, with $A<L$. Initially $A=\emptyset$ and $L=M$.

For each $s\subseteq A$ which is an initial segment of a member of $\BB|M$, the sets
$$
\{m\}\cup t,\qquad m\in L,\quad t\in\fin L,\quad \{m\}<t,\quad s\cup t\in\BB,
$$
form a front on $L$. Indeed, given an infinite subset of $L$, take its first element for $m$ and apply the definition of a front to $s$ followed by the rest of the set. The initial segment obtained cannot be shorter than $s$, since $s$ is itself an initial segment of a member of the front. We allow $t=\emptyset$ when $s\in\BB$. Colour each $\{m\}\cup t$ according as
$$
\abs{f_{s\cup t}(z_m)}\le\veps 2^{-j}
$$
or not. By Theorem~\ref{nw}, passing to an infinite subset of $L$, we may assume that the colour is constant for each of the finitely many $s$.

If the second colour occurs for some $s$, take $r>(1+\delta)2^j/(\theta\veps)$ and choose $r$ members $m$ of $L$ larger than $r$, forming a set $F$. Choose a finite $t$ in $L$ after $F$ with $s\cup t\in\BB$. Changing signs to agree with $f_{s\cup t}$, the sum of these $r$ blocks $z_m$ has dual norm at most $\theta^{-1}$ by (\ref{dualest}) since $\min J_m\ge 2m$, while its value under $f_{s\cup t}$ exceeds $r\veps 2^{-j}>(1+\delta)/\theta$. This contradicts (\ref{q1}).

Take $n_j=\min L$ and continue with $L\setminus\{n_j\}$. Put $N=\{n_1,n_2,\dots\}$. If $b\in\BB|N$ and $n_j\notin b$, take $s=b\cap\{n_1,\dots,n_{j-1}\}$ and $t=b\setminus s$ at step $j$. Thus $\abs{f_b(z_{n_j})}\le\veps 2^{-j}$, and summing over $j$ gives the conclusion.
\end{proof}

\begin{proposition}\label{fullnorm}
There are an infinite set $N\subseteq\N$ and linear functionals $f_R$ on $V$ dominated in modulus by $q$ such that
\begin{equation}\label{largeR}
 f_R(z_R)>1-2\delta,\qquad \sum_{n\in N\setminus R}\abs{f_R(z_n)}\le\delta
            \qquad(R\in\DD_{\beta,\alpha}|N).
\end{equation}
\end{proposition}

\begin{proof}
For each maximal $c\in\CC$ choose $G_c,f_c$ as in (\ref{success}). By Lemma~\ref{treefront} the maximal elements of $\CC$ form a front on some infinite set. By Lemma~\ref{offdiag} there is an infinite subset $M$ of this set such that
$$
        \sum_{n\in M\setminus c}\abs{f_c(z_n)}\le\delta
$$
for every maximal $c\in\CC$ contained in $M$.

Split any infinite subset of $M$ into two infinite sets $P,Q$. Choose $c=(n_1,\dots,n_k)$ in $P$ by Lemma~\ref{embedding}. Apply the lemma to $G_c$, prescribing the sign of $f_c(z_{n_i})$ at the leaf corresponding to $p_i$, with either sign allowed at zero. The degree bound follows from (\ref{analysis}) and the depth bound from the choice of $G_c$. Let $R$ be the set of marks of the resulting $(\beta,\alpha)$-descent tree.

Among the selected marks $n_i$, precisely those at nodes of ordinal greater than $\beta$ are omitted from (\ref{zR}). By Lemma~\ref{mask} the set of these omitted marks belongs to $\mathcal A_\alpha$. All other selected marks occur with the required depths and signs. The additional marks are in $Q\subseteq M\setminus c$ and their coefficients have modulus at most one. It follows from (\ref{success}) that
$$
       q(z_R)\ge f_c(z_R)>1-\delta-\delta.
$$
Thus every infinite subset of $M$ contains an $R\in\DD_{\beta,\alpha}$ for which $q(z_R)>1-2\delta$. By Theorem~\ref{nw} we may pass to an infinite subset of $M$ on which this holds for every member of the front.

The estimate on $f_c$ outside $c$ gives no information on the indices in $c\setminus R$. We therefore choose for each $R$ on this last subset a functional $f_R$ with $f_R(z_R)=q(z_R)$ and $\abs{f_R(v)}\le q(v)$ for all $v\in V$. A second application of Lemma~\ref{offdiag}, this time to $\DD_{\beta,\alpha}$, gives (\ref{largeR}).
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{proof}

We keep $V,q,\delta$ and the sequence $(z_n)$ of Section~\ref{large}. Recall that $(z_n)$ was chosen independently of $\alpha$. Put
$$
 V_0=\Big\{\sum_{n\in F}\epsilon_n\theta^{d_n}z_n:
       \emptyset\ne F\in\fin{\N},\ \epsilon_n=\pm1,\ d_n\in\Nz\Big\}.
$$
The countability of $V_0$ will be used at the end of the argument.

\begin{proposition}\label{onefamily}
For each countable ordinal $\alpha\ge1$ there exist $m_1<m_2<\dots$ and successive $w_i\in V_0$, with $\dnorm{w_i}\le1$, such that for the family $\mathcal L_\alpha$ determined by $(m_i)$ in Section~\ref{embed} we have
\begin{equation}\label{familyest}
 q(x)\ge(1-3\delta/\theta)
          \max\big\{\max_{i\in E}\abs{a_i},\theta\dnorm x\big\}
 \qquad\Big(x=\sum_{i\in E}a_iw_i,\ \emptyset\ne E\in\mathcal L_\alpha\Big).
\end{equation}
\end{proposition}

\begin{proof}
Fix $\alpha$ and choose $\beta,N$ and $f_R$ as in Proposition~\ref{fullnorm}. We shall use some of the $m_i$ to mark a tree given by Lemma~\ref{blocking}. At a leaf marked $m_i$ we want to attach a descent tree. When we choose $w_i$ we know neither the ordinal at this leaf nor the sign of the coefficient of $w_i$. There are, however, only finitely many possibilities for the ordinal, since the marks of all the ancestors have to come from $m_1,\dots,m_{i-1}$.

Choose $m_1\in N$. Having chosen $m_i$, let $O_i$ be the set of positive ordinals in $O(\{1,\dots,i-1\})$, as defined before Lemma~\ref{allowed}. For each $\zeta\in O_i$ choose two sets $R_{i,\zeta,+},R_{i,\zeta,-}$ in $\DD_{\beta,\zeta}|N$ as follows. First choose all the root marks distinct and greater than $m_i$ in $N$ and let $\nu_i$ be their sum. Complete the trees one at a time, using successive sets of nonroot marks in $N$ above $\nu_i$. This is possible by Lemma~\ref{descfront}. Put
$$
         w_i=\sum_{\zeta\in O_i}
              (z_{R_{i,\zeta,+}}-z_{R_{i,\zeta,-}}),
$$
and take $m_{i+1}\in N$ beyond all the marks just used. Each tree contributes its leaves and the sets of marks are disjoint. Thus $w_i\in V_0$, the $w_i$ are successive and $\min\supp w_i>2m_i$.

To estimate $\dnorm{w_i}$ use (\ref{descendants}) at the roots of all these trees. This writes $w_i$ as $\theta$ times a sum of at most $2\nu_i$ nonzero vectors of dual norm at most one, including the outside signs. They are successive since only nonroot marks occur, and their supports start after $2\nu_i$. Hence $\dnorm{w_i}\le1$ by (\ref{dualest}).

Let $\emptyset\ne E\in\mathcal L_\alpha$ and $0\ne x=\sum_{i\in E}a_iw_i$. By homogeneity suppose that
$$
                  \max\{\max_{i\in E}\abs{a_i},\theta\dnorm x\}=1.
$$
For each $a_i\ne0$ let $k_i\ge0$ be the integer with
$$
                  \theta^{k_i}\le\abs{a_i}<\theta^{k_i-1}.
$$
If some $\abs{a_i}=1$, take the tree consisting of the root marked $m_i$. Otherwise $\theta\dnorm x=1$, and we use the second assertion of Lemma~\ref{blocking}. In either case we obtain a marked tree $S$ with marks in $\{m_i:i\in E,\ a_i\ne0\}$, with degree equal to the mark at each nonleaf, and with depth $k_j$ at each leaf marked $m_j$.

Give $S$ ordinals by starting at $\alpha$ and using (\ref{ordinals}). All these ordinals are positive by the definition of $\mathcal L_\alpha$. At a leaf marked $m_j$ the ordinal $\zeta$ belongs to $O_j$. Let $R_j$ be $R_{j,\zeta,+}$ if $a_j>0$ and $R_{j,\zeta,-}$ if $a_j<0$. Replace the leaf by the tree with marks $R_j$, identifying the root with the leaf and replacing $m_j$ by the new root mark. All the new marks are strictly between $m_j$ and $m_{j+1}$, so the order is preserved.

Start now at $\beta+\alpha$. At each original node of $S$ of ordinal $\xi$, the new ordinal is $\beta+\xi$ by the choice of the sequences in Section~\ref{embed}. Thus each inserted tree starts at the required ordinal $\beta+\zeta$, and the resulting tree has set of marks $R\in\DD_{\beta,\alpha}|N$.

Let $\pi_R$ be the projection on the blocks $z_n$ with $n\in R$. Summing over the leaves of $S$, we have
\begin{equation}\label{graft}
 z_R=\sum_j\theta^{k_j}z_{R_j},\qquad
 \pi_R x=\sum_j\abs{a_j}z_{R_j}.
\end{equation}
Indeed, the original nodes, including the roots of the inserted trees, have ordinal greater than $\beta$. Each strict descendant of such a root retains its position among the children of its parent, hence its sign, and its depth increases by $k_j$. This proves the first identity. For the second, no $z_{m_i}$ occurs in any $w_j$, and the part of $w_j$ retained by $\pi_R$ at a leaf is exactly $(\sgn a_j)z_{R_j}$.

Since $1\le\abs{a_j}/\theta^{k_j}<\theta^{-1}$, by (\ref{graft}) and unconditionality in the original dual norm,
$$
 \dnorm{\theta^{-1}z_R-\pi_R x}
 \le(\theta^{-1}-1)\dnorm{z_R}\le\theta^{-1}-1.
$$
The coefficients of $x-\pi_R x$ on the $z_n$ have modulus at most one and their indices belong to $N\setminus R$. By (\ref{largeR}) and (\ref{q1}) we obtain
\begin{align*}
 q(x)&\ge f_R(x)\\
     &\ge\theta^{-1}f_R(z_R)-q(\theta^{-1}z_R-\pi_R x)
                    -\abs{f_R(x-\pi_R x)}\\
     &>\theta^{-1}(1-2\delta)-(1+\delta)(\theta^{-1}-1)-\delta
       =1-3\delta/\theta .
\end{align*}
This proves (\ref{familyest}).
\end{proof}

In particular, for any well-founded tree $\cF\subseteq\fin\N$, take $\alpha>\rk(\cF)$. By the observation following Lemma~\ref{allowed}, a subsequence of $(w_i)$ satisfies (\ref{familyest}) for the nonempty members of $\cF$.

\begin{proposition}\label{onespace}
There exists a block subspace $Y$ of $V$ on which $q(x)\ge(\theta-3\delta)\dnorm x$.
\end{proposition}

\begin{proof}
Let $\mathcal G$ be the tree of finite successive sequences in $V_0$ on whose span the stated inequality holds, including the empty sequence. If $\mathcal G$ is well founded, its rank is countable. Take $\alpha=\rk(\mathcal G)+1$ in Proposition~\ref{onefamily}. The map $E\mapsto(w_i)_{i\in E}$ sends $\mathcal L_\alpha$ into $\mathcal G$ and preserves proper extension. Induction on ranks gives $\rk(\mathcal G)\ge\rk(\mathcal L_\alpha)=\alpha$, a contradiction. An infinite branch gives $Y$ by continuity.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
By Proposition~\ref{lower} we need only the upper estimate. Let $q$ be an equivalent norm on $W$ and let $\veps>0$. Choose $0<\delta<\theta/10$ so small that, with $\kappa=\theta-3\delta$,
$$
                \frac{(1+\delta)^2}{(1-\delta)\kappa}\le\frac1\theta+\veps.
$$
Take a block subspace $V_1$ and $\Phi\colon V_1\to W$ as in Lemma~\ref{pert} with $\tau=\delta$. For each block subspace $V$ of $V_1$ put $s(V)=\sup\{q(\Phi v):v\in V,\ \dnorm v=1\}$ and let $s_0$ be the infimum of these numbers. Since $\Phi$ is bounded below, $s_0>0$. Fix $V$ with $s(V)\le(1+\delta)s_0$. Then $q(\Phi\cdot)/s_0$ satisfies (\ref{q1}) and (\ref{q2}) on $V$. By Proposition~\ref{onespace} there is a block subspace $Y_1$ of $V$ on which
$$
       \kappa s_0\dnorm x\le q(\Phi x)\le(1+\delta)s_0\dnorm x .
$$
Since $(1-\delta)\dnorm x\le\dnorm{\Phi x}\le(1+\delta)\dnorm x$, $Y=\Phi(Y_1)$ is a closed infinite dimensional subspace of $W$. Putting $c=\kappa s_0/(1+\delta)$ we get
$$
 c\dnorm y\le q(y)\le\frac{(1+\delta)^2}{(1-\delta)\kappa}\,c\dnorm y
       \le\Big(\frac1\theta+\veps\Big)c\dnorm y\qquad(y\in Y).
$$
It follows that $d(W,q)\le1/\theta+\veps$. Since $q$ and $\veps$ are arbitrary, $D(W)\le1/\theta$.
\end{proof}

\section{Final remarks}\label{remarks}

For an infinite dimensional Banach space $X$ put $B(X)=\sup_Y D(Y)$, where the supremum is taken over all infinite dimensional subspaces $Y$ of $X$, including $X$ itself. The following observation will be used twice.

\begin{lemma}\label{comparison}
Let $p$ and $r$ be equivalent norms on an infinite dimensional Banach space $X$, and denote by $B_p$ and $B_r$ the corresponding values of $B(X)$. Then
$$
B_r^{1/2}\le B_p\le B_r^2.
$$
\end{lemma}

\begin{proof}
By symmetry it suffices to prove that $B_p\le B_r^2$. We may assume that $B_r<\infty$. Fix $A>B_r$. Let $W$ be an infinite dimensional subspace of $X$ and let $q$ be an equivalent norm on $W$. By the definition of $B_r$ there are an infinite dimensional subspace $Z$ of $W$ and $a>0$ such that $a\,r\le p\le A a\,r$ on $Z$. Applying the definition again, this time to $q$ on $Z$, we find an infinite dimensional subspace $Y$ of $Z$ and $b>0$ such that $b\,r\le q\le A b\,r$ on $Y$. Hence
$$
\frac{b}{Aa}\,p(y)\le q(y)\le\frac{Ab}{a}\,p(y)\qquad(y\in Y).
$$
Thus $d((W,p),q)\le A^2$. Since $W$ and $q$ were arbitrary, $B_p\le A^2$. Letting $A$ decrease to $B_r$ completes the proof.
\end{proof}

It follows that if $X$ is isomorphic to an infinite dimensional subspace of $T_\theta^*$, then
$$
\theta^{-1/2}\le B(X)\le\theta^{-2}.
$$
Indeed, if $J$ is an isomorphism of $X$ onto such a subspace, put $r(x)=\dnorm{Jx}$. By Theorem~\ref{main} we have $B_r=1/\theta$, and the assertion follows from Lemma~\ref{comparison}.

We apply this observation to the Schreier families of higher finite order. Recall that
$$
\Sc_1=\{\emptyset\}\cup\{F\in\fin\N:0<\abs F\le\min F\},
$$
and that $\Sc_{n+1}$ consists of $\emptyset$ and all unions $F_1\cup\dots\cup F_k$ of successive nonempty members of $\Sc_n$ with $k\le\min F_1$. We denote by $T(\Sc_n,\theta)$ the space obtained by replacing the condition $l\le\min E_1$ in (\ref{implicit}) by $\{\min E_1,\dots,\min E_l\}\in\Sc_n$. Thus $T(\Sc_1,\theta)=T_\theta$.

\begin{proposition}\label{finiteorder}
Let $0<\theta<1$ and put $X_n=T(\Sc_n,\theta)^*$ for $n\ge1$. Then
$$
\theta^{-1/(2n)}\le B(X_n)\le\theta^{-2/n}.
$$
In particular, $D(W)\le\theta^{-2/n}$ for every infinite dimensional subspace $W$ of $X_n$, and for fixed $\theta$ we have $\lim_{n\to\infty} B(X_n)=1$.
\end{proposition}

\begin{proof}
Put $\eta=\theta^{1/n}$. By L\'opez-Abad and Manoussakis \cite[Proposition~2.6]{LM08}, $T(\Sc_n,\theta)$ is a renorming of $T_\eta$. Thus $X_n$ is isomorphic to $T_\eta^*$ and the preceding observation gives
\begin{equation*}
\theta^{-1/(2n)}=\eta^{-1/2}\le B(X_n)\le\eta^{-2}=\theta^{-2/n}.\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{nondist}]
Choose $0<\theta_n<1$ with $\theta_n\to1$ and put $Z_n=T_{\theta_n}^*$. Let
$$
X=\Big(\bigoplus_{n=1}^\infty Z_n\Big)_{T^*},\qquad
\norm{x}_X=\Norm{\sum_{n=1}^\infty\norm{x_n}_{Z_n}e_n^*}_{T^*},\quad x=(x_n).
$$
Like $T^*$ and the spaces $Z_n$, $X$ is reflexive and has a $1$-unconditional basis.

For any equivalent norm $r$ on $X$ write $D_r(Y)$ and $B_r(Y)$ for the constants of $Y$ with the restriction of $r$. By restricting to $Z_n$ and using Lemma~\ref{comparison} and Theorem~\ref{main} we get
$$
1\le D_r(X)\le D_r(Z_n)\le B_r(Z_n)\le B(Z_n)^2=1/\theta_n^2.
$$
Letting $n\to\infty$ gives $D_r(X)=1$, in particular $D(X)=1$. On the other hand, choosing a unit vector in each $Z_n$ gives an isometric copy of $T^*$ in $X$, so $B(X)\ge2$.

By reflexivity it suffices to rule out copies of $\ell_p$, $1<p<\infty$. Suppose $J\colon\ell_p\to X$ is an embedding with $\norm{Ju}_X\ge\norm u_p$ for all $u\in\ell_p$. Denote the coordinate projections by $P_n$ and put $Q_m=\sum_{n=1}^m P_n$, $Q_0=0$.

No $Z_n$ contains a copy of $\ell_p$, since this would give a block sequence equivalent to the unit vector basis of $\ell_p$, contrary to (\ref{dualest}). Since every infinite dimensional subspace of $\ell_p$ contains a copy of $\ell_p$, each $P_nJ$ is strictly singular, and so is each $Q_mJ$. Thus we can choose normalized successive blocks $u_j$ in $\ell_p$ and integers $0=m_0<m_1<\dots$ with
$$
\norm{Q_{m_{j-1}}Ju_j}_X+\norm{(I-Q_{m_j})Ju_j}_X<2^{-j-1}.
$$
First choose $u_j$ in a tail of $\ell_p$ to make the first term small, then take $m_j$ large. Put $x_j=(Q_{m_j}-Q_{m_{j-1}})Ju_j$. Since $\sum_j\norm{Ju_j-x_j}_X<1/2$, for any finitely supported sequence of scalars $(a_j)$ we have
$$
\Norm{\sum_j a_j(Ju_j-x_j)}_X\le\tfrac12\max_j\abs{a_j}\le\tfrac12\Norm{\sum_j a_ju_j}_p.
$$
Thus $(x_j)$ is equivalent to the unit vector basis of $\ell_p$.

For each $j$ put $v_j=\sum_{m_{j-1}<n\le m_j}\norm{P_nx_j}_{Z_n}e_n^*$. Since the $x_j$'s have disjoint supports and $(e_n^*)$ is $1$-unconditional, we have
$$
\Norm{\sum_j a_jx_j}_X=\Norm{\sum_j a_jv_j}_{T^*}.
$$
Thus $(v_j)$ spans a copy of $\ell_p$ in $T^*$, a contradiction.
\end{proof}

By reflexivity, Theorem~\ref{main} also gives a sharp estimate for quotients of $T_\theta$.

\begin{corollary}\label{quotients}
Let $X$ be an infinite dimensional quotient of $T_\theta$ with quotient norm $p$. For every equivalent norm $q$ on $X$ and every $\veps>0$ there exist an infinite dimensional quotient $X/Z$ and a constant $c>0$ such that the quotient norms $\bar p$ and $\bar q$ satisfy
$$
c\bar p(u)\le\bar q(u)\le\Big(\frac1\theta+\veps\Big)c\bar p(u)
\qquad(u\in X/Z).
$$
For each such $X$ the constant $1/\theta$ is best possible.
\end{corollary}

\begin{proof}
Write $X=T_\theta/M$ and identify $(X^*,p^*)$ with $M^\perp\subseteq T_\theta^*$. Since $X$ is reflexive, every closed subspace $Y$ of $X^*$ is of the form $Z^\perp=(X/Z)^*$, where $Z=\bigcap_{f\in Y}\ker f$. The duals of $\bar p$ and $\bar q$ are the restrictions of $p^*$ and $q^*$ to $Y$.

For $A\ge1$ the inequalities $c\bar p\le\bar q\le Ac\bar p$ are equivalent to
$$
(Ac)^{-1}p^*\le q^*\le c^{-1}p^*\quad\mbox{on }Y.
$$
Thus the infimum of the constants $A$ over all infinite dimensional quotients of $X$ and all $c>0$ is $d(X^*,q^*)$. By Theorem~\ref{main} this is at most $1/\theta$.

If $q$ is the quotient norm on $X$ induced by $\abs\cdot_k$ on $T_\theta$, then $q^*=q_k|_{X^*}$. By Proposition~\ref{lower},
$$
d(X^*,q^*)=\frac{1-(1-\theta)^k}{\theta}.
$$
Letting $k\to\infty$ proves the last assertion.
\end{proof}

The conclusion of Lemma~\ref{blocking} fails for $T_\theta$ even if we replace $\theta^{-1}$ in the hypothesis by an arbitrary $C>0$. Indeed, choose an integer $p>C/\theta$, integers $p\le m_1<\dots<m_p$ and successive normalized blocks $w_i$ in $T_\theta$ with $2m_i\le\min\supp w_i$. Taking $a_i=1$ for all $i$, we have $\norm{\sum_{i=1}^p w_i}\ge\theta p>C$ by (\ref{implicit}). However, the root of a tree as in the lemma would have at least $p$ children. This requires at least $p+1$ distinct marks, whereas only $p$ are available. The blocks can be chosen in any block subspace of $T_\theta$.

\medskip
\noindent\textbf{Declaration on the use of AI.} Adi Tcaciuc made extensive use of \mbox{GPT-6.3 Astra} (OpenAI) and \mbox{Claude Opus 5.6} (Anthropic) in the research and preparation of this paper, including the development and checking of proofs. Through extended interactions, he guided the investigation and critically examined the resulting arguments. He revised the manuscript extensively to simplify the arguments and greatly improve the quality of the exposition. He takes full responsibility for the contents of the paper.

\end{document}